\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\author{Sultan Zhanakhmetov\\[2pt]
\small\href{mailto:sultan.zhanakhmetov@gmail.com}{\texttt{sultan.zhanakhmetov@gmail.com}}\\[-1pt]
\small\href{https://orcid.org/0009-0001-4191-7689}{ORCID: 0009-0001-4191-7689}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathcal H}
\newcommand{\ind}{\mathbf1}

\newcommand{\sech}{\operatorname{sech}}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\arctanh}{\operatorname{arctanh}}
\title{Sharp singular-value asymptotics for the integrated Hausdorff moment operator}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For the operator $A$ that maps a function to the Hausdorff moments of its Volterra integral, we obtain
\[
 \sigma_k(A)=e\sqrt{8\pi}\,k^{-1/2}e^{-\pi\sqrt{k}}(1+o(1)),
 \qquad e\sqrt{8\pi}=13.627444179\ldots .
\]
We extend the spectral counting method developed in our earlier work on diffusion Gramians to the weighted Cauchy matrix associated with $A$. An averaged estimate for long-range interactions and a modified sampling multiplier allow us to match the discrete and continuous contributions to the count. We retain the linear term when removing the smoothing. This term determines the constant $e\sqrt{8\pi}$.
\end{abstract}

\section{Introduction and reduction}
For $f\in L^2(0,1)$ and $j=1,2,\ldots$ consider the operator of Gerth and Hofmann \cite{GH},
\[
 (Af)_j=\int_0^1 s^{j-1}\int_0^s f(u)\,du\,ds
 =\int_0^1\frac{1-u^j}{j}f(u)\,du .
\]
Gerth and Hofmann \cite[Open Question 2]{GH} asked whether the composite problem is moderately or exponentially ill-posed. Hofmann and Math\'e \cite{HMa} obtained bounds of the form $c_1 e^{-c_2 k}\le \sigma_k(A)\le c_3 k^{-3/2}$ with positive constants. The anonymous preprint \cite{HM} gives the leading law $-\log\sigma_k(A)\sim\pi\sqrt{k}$. An earlier public post \cite{Post} also states this limit. The decay is faster than any power and slower than geometric decay. We are not aware of an earlier formula with relative error $o(1)$.

The fixed-mass asymptotics for weighted Cauchy matrices in \cite{Z20} motivated our prediction of the prefactor. We prove the prediction by extending the method of \cite{Z} for diffusion Gramians. The key is to compute the counting function in Corollary~\ref{count} up to an error $o(u)$. The $u\log u$ correction produces the power $k^{-1/2}$, while the linear coefficient fixes the multiplicative constant. In the present problem the logarithmic interaction has a longer tail, which requires the averaged estimate in Section~5.
\begin{theorem}\label{main}
With singular values in decreasing order from one,
\[
 \sigma_k(A)=e\sqrt{8\pi}\,k^{-1/2}\exp(-\pi\sqrt k)(1+o(1)).
\]
\end{theorem}
\begin{corollary}\label{count}
For $N_A(u)=\#\{k:\sigma_k(A)>e^{-u}\}$, as $u\to\infty$,
\[
 \pi^2 N_A(u)=u^2-2u\log u+(2+\log(8\pi^3))u+o(u).
\]
\end{corollary}
At a noise level $\delta$, the choice $u=\log(1/\delta)$ counts the singular components retained by a truncated singular value decomposition with absolute cutoff $\delta$. Section~\ref{num} compares the two approximations to this count. Recoverability also depends on the unknown function and the noise.

\subsection*{Reduction to a weighted Cauchy matrix}
Let $d_j=1/(j+1)$. Subtracting the row means, or integrating directly, gives
\[
 (AA^*)_{ij}=d_i d_j+\frac{d_i d_j}{i+j+1}.
\]
Indeed the centered row equals $(1/(j+1)-u^j)/j$. Both terms are positive. Consider instead the trace-class Gram matrix
\begin{equation}\label{grid}
 y_j=j+1/2,\quad j\ge0,\qquad P_{ij}=\frac1{y_i y_j(y_i+y_j)}
\end{equation}
of the functions $e^{-y_j s}/y_j$ on $\R_+$. Its diagonal is summable and every finite section is strictly positive. We will prove, with $c_0=\log(32\pi^3)$,
\begin{equation}\label{goal}
4\pi^2N(t)=t^2-4t\log t+(4+2c_0)t+o(t),\quad N(t)=\#\{k:\lambda_k(P)>e^{-t}\}.
\end{equation}
To see why this suffices, compress $P$ and $AA^*$ to indices $j\ge m\ge1$. The second term in the latter compression is the former conjugated by the diagonal $D_{jj}=y_j/(j+1)\in[\delta_m,1]$ with $\delta_m=(m+1/2)/(m+1)$. By the min--max principle its eigenvalues lie between $\delta_m^2$ and one times the corresponding compressed eigenvalues (use the change of variables $v\mapsto Dv$). Interlacing for compression and rank one yields, for $k>m$,
\[
 \delta_m^2\lambda_{k+m}(P)\le \sigma_k(A)^2\le\lambda_{k-m}(P).
\]
Thus any fixed shift with limiting ratio one can be discarded by taking $k\to\infty$ first and then $m\to\infty$.

\section{The logarithmic gas}
Set $x_j=\log y_j$, $R_t=e^tP(1+e^tP)^{-1}$ and $M(t)=\Tr R_t$. Assign a finite index set $S$ probability $e^{t|S|}\det P_{S,S}/\det(1+e^tP)$. Expansion in principal minors and differentiation in one row weight give $\Pr(j\in S)=(R_t)_{jj}$. Finite-section identities pass to the limit by positivity of the sums and norm convergence of resolvents.
The negative log of the unnormalized weight is
\[
 \sum_{i\in S}(3x_i+\log2-t)+\sum_{i<j\in S}K(x_i-x_j),
 \qquad K(u)=2\log\coth(|u|/2).
\]
For $t\ge2$ the expected occupancy of any part of $[l,l+1)$ in log coordinates is $O(1+t)$, even conditional on the exterior. Indeed the sum of individual activities is $O(e^{t-2l})$ by \eqref{grid} and $l$ is bounded below for nonempty blocks. Comparison with the empty block bounds the conditional probability of $m$ particles by
$(C_1e^{t-2l})^m e^{-K(1)m(m-1)/2}/m!$.
Above a large multiple of $1+t$ this has a Gaussian tail. For $l>t$ the expected occupancy is $O(e^{t-2l})$ by deleting one particle. Thus $M(t)=O(t^2)$.

\section{Energy bounds}
Use $\widehat v(\xi)=\int e^{-ix\xi}v(x)\,dx$ and inverse factor $1/(2\pi)$. For $|\epsilon|\le1/10$,
\[
 K(u)=4\sum_{j\ge0}\frac{e^{-(2j+1)|u|}}{2j+1},\qquad
 \widehat{K(\cdot)\cosh(\epsilon\cdot)}(\xi)\asymp (1+|\xi|)^{-1}.
\]
The transform of $e^{-a|u|}$ is $2a/(a^2+\xi^2)$. Averaging the terms with $a\pm\epsilon$ gives a sum comparable to $\sum_{m\ge1}(m^2+\xi^2)^{-1}$. In particular the energy is equivalent to the squared $H^{-1/2}$ norm. For $w(x)=e^{-\epsilon x}$ symmetrization gives
\begin{equation}\label{coerc}
\int w^2v(K*v)=\langle wv,(K\cosh(\epsilon\cdot))*(wv)\rangle
\ge c\|wv\|_{H^{-1/2}}^2
\end{equation}
for the real densities used below, supported on left half-lines with $O(e^x)$ decay at the left end.

\section{The first part of the grid}
Write $J=\lceil t^{10}\rceil$, $X=\log J$, $J_{\rm out}=\lceil t^{500}\rceil$, $Y=\log J_{\rm out}$,
$b=\pi$, $C=\log(2\pi)$ and $L=t+C$. Condition on the selected indices $S_{\rm out}$ with $j\ge J_{\rm out}$. In the continuous comparison only, use the reference positions of these exterior nodes:
\[
 V(x)=\sum_{j\in S_{\rm out}}K(x-\log(j+1/2)).
\]
These midpoints are the actual nodes and the first exterior node lies strictly to the right of the cut. On $x<Y$ minimize
\[
 \mathcal J(f)=\tfrac12\langle f,K*f\rangle+\int_{-\infty}^Y(2x-L+V(x))f(x)\,dx,
 \quad 0\le f\le e^x,
\]
extending by zero. The feasible set is weakly compact in $L^2$, the quadratic form strictly positive and weakly lower semicontinuous. The left tail of the linear term is uniformly negligible for each fixed exterior configuration. Thus a unique minimizer $f_*$ exists. Its mass is $O(t(1+Y))$: on $\{f_*>0\}$ the first variation gives $K*f_*+2x-L+V\le0$ almost everywhere. Each unit block to the right of zero with positive mass therefore has mass at most $L/K(1)$, and the negative axis contributes at most one.

Given $f$, select each $i<J_{\rm out}$ independently with probability
$p_i=\int_i^{i+1}f(\log s)\,ds/s$. Write $m=\sum p_i$, and let $E$ denote the discrete energy with exterior-only terms removed. Write $B=|S_{\rm out}|/J_{\rm out}$. For every finite exterior configuration,
\begin{equation}\label{round}
 |\E_p E-\mathcal J(f)|\le C_2[1+(1+Y+B)m].
\end{equation}
Indeed the $t$ terms agree exactly. The remaining one-body discrepancy is $O((1+Y)m+1)$ since the density in $s$ is at most one and $\int_0^1|\log s|ds=1$.
The interaction in these variables is $2\log((s+v)/|s-v|)$. On the same or adjacent cells the kernel is bounded by $O(1+Y)+2\log^+(1/|s-v|)$, integrable against the bounded densities. Exterior midpoints are separated from the cut by at least $1/2$. Discrete pairs of adjacent nodes cost $O(1+Y)$, and there is no discrete diagonal term. This gives $O((1+Y)m)$ for the near pairs, including the continuous diagonal cells. For indices differing by $d\ge2$ both partial derivatives are $O(1/d)$. Summing to index $2J_{\rm out}$ costs $O((1+Y)m)$.
For an occupied exterior index $j>2J_{\rm out}$ the inner variation is $O(1/j)$, so the total is $O(Bm)$. Here summation over all possible exterior indices would give a divergent harmonic series.
Put $f_S(x)=e^x\ind_{\{\lfloor e^x\rfloor\in S\}}$ below $Y$ and zero above. Estimate \eqref{round} applies to this filled-cell density with probabilities zero or one. The conditional Gibbs law minimizes expected energy minus entropy by nonnegativity of relative entropy. Its entropy is at most
$J_{\rm out}\log(1+1/J_{\rm out})+(\log J_{\rm out})\E(|S\cap[0,J_{\rm out})|\mid S_{\rm out})$
by comparison with weights $J_{\rm out}^{-m}$. The conditional mean here is $O(t(1+Y))$ by Section 2. Comparing with the independent law of $f_*$ gives, after averaging over the exterior using $\E B=O(t^2/J_{\rm out})$ and the uniform conditional mass bounds for both laws,
$\E[\mathcal J(f_S)-\mathcal J(f_*)]=O(t(1+Y)^2)$.
The first variation towards $f_S$ is nonnegative, hence
\begin{equation}\label{energy}
 \E\|f_S-f_*\|_{H^{-1/2}}^2=O(t(1+Y)^2).
\end{equation}

\section{Screening the distant boundary}
Put $I=\pi^2$, $\mu=\log2$, $G=2/\pi$. On the positive half-line define
\[
 g(u)=\frac{2e^{-u}}{\pi\sqrt{1-e^{-2u}}},\qquad h(u)=(1-e^{-2u})^{-1/2},
\]
and extend both by zero on the left. Subscripts $+$ and $-$ denote integration against the kernel at $u$ with function argument $x-u$ and $x+u$, respectively. Their Laplace transforms are $\mathrm B(1/2+p/2,1/2)/\pi$ and $\mathrm B(p/2,1/2)/2$. The product is $1/p$, so $g*h=\ind_{(0,\infty)}$. Evaluation and differentiation give $\int g=1$, $\int ug=\mu$, $\int e^{-u}g=G$. For $h_0=h-\ind_{(0,\infty)}$, expansion at zero gives $\int h_0=\mu$ and $h_0(u)=O(e^{-2u})$ at infinity. Substitution $v=e^{-2u}$ gives, for $x>0$,
\[
 \int_0^\infty g(u)g(u+x)\,du=(4/\pi^2)\arctanh(e^{-x}),\qquad K*=I g_-g_+.
\]
Choose $a,D_0$ by $IGe^a=L+2\mu-2a=D_0$. Define on the full line
\[
 F(x)=\min(Ge^x,(L+2\mu-2x)/I),\qquad
 f_\ell=h_+ F'= F+(h_0)_+ F'.
\]
Then $g_+f_\ell=F$ by convolution. For $x\le a$ we have $f_\ell=e^x$ by the transform product at one. Everywhere $f_\ell\le e^x$ since $F'\le Ge^x$. For $a<x<Y$, $F'\ge-2/I$ gives $f_\ell\ge(L-2x)/I>0$ for large $t$. Averaging $IF(x+u)$ against $g$ shows $K*f_\ell\le L-2x$ with equality on $x\ge a$. The continuation beyond $Y$ may change sign and is $O(t+|x|+1)$ there. All convolutions above converge absolutely at each point by the exponential left tail and the integrable singularities.

Set $v=f_*-f_\ell$ below $Y$ and zero elsewhere. The two first-variation signs on $x<Y$, multiplied by $w^2v$ with $\epsilon=1/100$, yield
\[
 \int w^2v(K*v)\le\int_{x<Y}w^2|v|
 \left(V+|K*(f_\ell\ind_{[Y,\infty)})|\right).
\]
The parenthesis is $O(e^{-(Y-x)}[t+(1+Y)|S_{\rm out}|])$ by the logarithmic singularity, the gap $\log(1+1/(2J_{\rm out}))$ and exponential decay away from zero. On $[0,Y]$ the mass of $|v|$ is $O(t(1+Y))$ by the preceding bounds and $e^a=O(t)$. On the left $|v|\le 2e^x$. Thus \eqref{coerc} and $\E|S_{\rm out}|=O(t^2)$ give
\[
 \E\|wv\|_{H^{-1/2}}^2=O(t^3(1+Y)^2e^{-2\epsilon Y}).
\]

Smooth $\ind_{[-\log t,X]}$ by convolution with $t^{12}\psi(t^{12}x)$ for a fixed smooth probability density supported in $(-1,1)$. In computing the mass to $X$ the error for each density is $O(t^{-1}+e^Xt^{-12})$. The smoothed function has $H^{1/2}$ norm $O(\sqrt{\log t})$: bound its transform by the minimum of the interval length and $2/|\xi|$, with rapid decay past $t^{12}$. Multiplication by $w^{-1}$ increases this bound by at most $O(e^{\epsilon X})$ by capping the multiplier at $X+1$ and interpolating the $L^2$ and $H^1$ bounds. Duality and \eqref{energy} give
\[
 \sum_{j<J}(R_t)_{jj}=\int_{-\infty}^X f_\ell(x)\,dx+o(t),
\]
since the errors are $O(\sqrt t\log^{3/2}t)$ and
$O(e^{\epsilon(X-Y)}t^{3/2}(1+Y)\sqrt{\log t})$.
The cut here is by index because the cells in $f_S$ are fixed.

Integrating $IF$ to $X$ gives $D_0+[D_0^2-(L+2\mu-2X)^2]/4$.
The other term integrates to $\int_0^\infty h_0(u)IF(X-u)du=\mu(L+2\mu-2X)+O(1)$ by the finite first moment and $X-a\sim9\log t$. Hence
\begin{equation}\label{head}
 \sum_{j<J}(R_t)_{jj}=\frac{D_0^2+4D_0-(L-2X)^2}{4\pi^2}+o(t).
\end{equation}
\section{Sampling without an analytic change of grid}
We have $P_{ij}=e^{-3(x_i+x_j)/2}k(x_i-x_j)$ where
\[
 k(x)=\tfrac12\sech(x/2),\qquad r(\xi)=\widehat k(\xi)=\pi/(\cosh(b\xi)).
\]
Let $\HH$ have norm $\int|\widehat f|^2/r\,d\xi/(2\pi)=\|f\|_{\HH}^2$. Its reproducing kernel is $k$. By Plancherel the squared norm equals $1/(2\pi)$ times the sum of the squared boundary $L^2$ norms on $\Im x=\pm\pi/2$. Indeed the horizontal Fourier transforms are $e^{-y\xi}\widehat f(\xi)$ at height $y$ by the Cauchy--Riemann equations, first locally in frequency and then by the norm bounds. This also proves the converse for holomorphic functions with uniformly bounded horizontal norms. Bounded analytic multipliers of modulus at most one therefore act contractively.

Write
\[
 B_d(f)=\sum_j y_j^{-3}|f(x_j)|^2,\qquad B_c(f)=\int e^{-2x}|f(x)|^2dx.
\]
The map $Tf=(y_j^{-3/2}f(x_j))_j$ satisfies $TT^*=P$. By the norm of point evaluation in the two metrics,
\[
 (R_t)_{jj}=e^{t-3x_j}\sup_{f\ne0}
 \frac{|f(x_j)|^2}{\|f\|_{\HH}^2+e^tB_d(f)},\qquad
 q(t-2x)=e^{t-2x}\sup_{f\ne0}
 \frac{|f(x)|^2}{\|f\|_{\HH}^2+e^tB_c(f)}.
\]
The first formula follows from $R_t=e^tT(1+e^tT^*T)^{-1}T^*$ by duality. The second supremum uses only finite $B_c$. Translation gives dependence on $t-2x$ alone. The function $q$ is nondecreasing and $q(T)\le k(0)e^T$.

\begin{lemma}\label{sample}
For $m_t(x)=\exp(-t^3e^{-x/2})$ and large $t$,
\[
 |B_d(m_tf)-B_c(m_tf)|
 \le C_3 t^{-2}B_c(m_tf)+C_3 e^{-2t}\|f\|_{\HH}^2 .
\]
\end{lemma}
\begin{proof}
Set $h(z)=e^{-z}m_t(z)f(z)$. The multiplier is uniformly bounded on $|\Im z|\le\pi/2$ since its modulus is at most
$e^{-\Re z}\exp(-t^3e^{-\Re z/2}/\sqrt2)$. Hence $\|h\|_{\HH}\le C_4\|f\|_{\HH}$. Splitting the Fourier integral at $|\xi|=10t$ yields
\[
 \|h'\|_2\le 10t\|h\|_2+O(e^{-3t})\|f\|_{\HH},
\]
since $\sup_{|\xi|>10t}\xi^2 r(\xi)=O(e^{-6t})$.
Put $p(s)=s^{-1}|h(\log s)|^2$ and $M_0=\lceil t^3\rceil$.
Both $\sum_{j<M_0}p(y_j)$ and $\int_0^{M_0}p(s)ds$ are $O(e^{-ct^{3/2}})\|f\|_{\HH}^2$ by the uniform evaluation bound and the mask. For $j\ge M_0$ compare $p(y_j)$ with the integral on $[j,j+1]$. The intervals joining each cell to its sample have bounded overlap by \eqref{grid} and lie above $M_0/2$. The total absolute error is at most
\[
 C_5\int_{M_0/2}^\infty |p'(s)|ds
 \le \frac{2C_5}{M_0}(\|h\|_2^2+2\|h\|_2\|h'\|_2).
\]
Now $\|h\|_2^2=B_c(m_tf)$, proving the claim.
\end{proof}

Test each supremum with the masked functions from the other. The mask contracts $\HH$ and decreases both forms. In the reverse comparison absorb the relative term in Lemma~\ref{sample} into the left side before multiplying by $e^t$. Thus the denominator increases by at most a factor $1+O(t^{-2})$. For $j\ge J$, $m_t(x_j)=1+O(t^{-2})$, so uniformly
\begin{equation}\label{tail}
 (R_t)_{jj}=(1+O(t^{-2}))y_j^{-1}q(t-2x_j).
\end{equation}

\section{The continuous evaluation problem}
We prove
\begin{equation}\label{qasy}
 q(T)=(T+C)/(\pi b)+o(1)\qquad(T\to\infty).
\end{equation}
\subsection{A strip factor}
Take $U=e^W$ in $0<\Im z<1$ with $\Re W$ the harmonic extension of zero below and $\ell(\xi)=\tfrac12\log r(\xi)$ above. Specifically convolve $\ell$ with
\[
 \mathcal P_y(v)=\frac{\sin(\pi y)}{2(\cosh(\pi v)+\cos(\pi y))},\qquad 0<y<1.
\]
This harmonic kernel has mass $y$ and tends to the identity kernel at the upper edge. A harmonic conjugate exists since the strip is simply connected. Thus
$|U(\xi)|=1$, $|U(\xi+i)|^2=r(\xi)$ and $|U|\le\sqrt{\pi}$.
The first absolute moment of the kernel is uniformly bounded, so $|\Re W|\le C_6(1+|\Re z|)$. Local real analyticity of the data allows reflection after subtracting a local analytic extension with the given real part. Reflect below by $W(z)=-\overline{W(\bar z)}$.

Uniformly on $|\Im z|\le1/2$ as $\Re z\to\pm\infty$,
\begin{equation}\label{Wexp}
 W(z)=-iCz/2\ \pm ibz^2/4+ic_\pm+O(e^{-\gamma|\Re z|})
\end{equation}
for real $c_\pm$ and some $\gamma>0$. Indeed $\ell(\xi)=(C-b|\xi|)/2+O(e^{-2b|\xi|})$ at infinity. The extension of each affine asymptote is $y(C\mp b\xi)/2$ by evenness. Subtracting it gives exponentially small real part up to height $3/4$ at the corresponding end by exponential decay of the kernel away from zero. After reflection, interior gradient estimates give exponential decay of the derivative of the analytic difference up to height $1/2$. Integration along horizontal and vertical segments proves \eqref{Wexp}.

\subsection{Isometry}
Put $F(x)=e^{-x}f(x)$ and $\widehat F=U\widehat{g_1}$ on the real axis. This gives a bijection between $f\in\HH$ with finite $B_c$ and $g_1\in L^2((1+e^{2x})dx)$ with
\[
 B_c(f)=\|g_1\|_2^2,\qquad \|f\|_{\HH}^2=\int e^{2x}|g_1(x)|^2dx.
\]
Indeed if $v,e^xv\in L^2$, the horizontal transforms of $e^{yx}v$ form a holomorphic extension of $\widehat v$ with bounded horizontal $L^2$ norms and the indicated upper trace. Conversely the inverse Fourier transform on height $y$ equals $e^{yx}$ times the bottom inverse transform, by the Cauchy--Riemann equations locally in physical space and passage to the edges by the bounded norms. From $g_1$ to $F$ multiplication by $U$ is bounded, and the upper modulus absorbs the factor $1/r$. Conversely multiply $\widehat F/U$ first by $e^{-\delta z^2}$ for $0<\delta<1$. Its horizontal norms are bounded for each $\delta$ by the growth estimate on $1/U$ and uniformly in $\delta$ on both edges by the moduli there. Logarithmic convexity by the preceding representation and H\"older, followed by Fatou, gives the required bound for the quotient.

Let $u$ be the distributional inverse transform of $U$ on the real axis. For $0<y<1/2$, $e^{yx}u\in L^2$ with transform $U(\xi+iy)$ by \eqref{Wexp} and a contour shift against Fourier transforms of compactly supported smooth tests. In particular $u$ is locally square integrable. For smooth compactly supported $g_1$ we have $F=u*g_1$. Evaluation extends by Cauchy--Schwarz to the norm with weight $1+e^{2x-t}$ since $(1+e^{-T-2v})^{-1}\le C_T e^{2yv}$ on both tails. Density and the isometry thus give
\[
 q(T)=\int_{\R}\frac{|u(v)|^2}{1+e^{-T-2v}}\,dv .
\]

\subsection{Inversion}
For real $0<s<1/2$, Tonelli, Euler's integral and Plancherel at height $s$ give
\[
 \int e^{-sT}q(T)dT=\frac{\pi}{\sin\pi s}\mathcal A(s),\qquad
 \mathcal A(s)=\frac1{2\pi}\int_{\R}
 \exp\{W(\xi+is)-W(\xi-is)\}\,d\xi .
\]
Reflection gives the difference in the exponent. The height is $s$ because integrating in $T$ gives the density $e^{2sv}|u(v)|^2$ times $\pi/\sin(\pi s)$. Both sides extend holomorphically to $0<\Re s<1/2$ by local domination. Denote the exponential by $B_s(\xi)$. For $0\le\Re s\le1/4$ its modulus is at most $\pi$ by reflection. For $|\xi|\ge2+2|\Im s|$ both arguments are at the same end, the constants cancel, and \eqref{Wexp} gives
$B_s(\xi)=e^{s(C-b|\xi|)}(1+O(e^{-\gamma|\xi|/2}))$.
Hence
\[
 \mathcal A(s)=\frac{e^{sC}}{\pi b s}+\mathcal B(s),\qquad
 \mathcal B(s)=\frac1{2\pi}\int_{\R}(B_s(\xi)-e^{s(C-b|\xi|)})d\xi .
\]
The difference integral extends continuously to the imaginary axis, with bound $O(1+|\Im s|)$. Near zero it is holomorphic even for small negative real parts by the same tail estimate with $b|\Re s|<\gamma/2$, and $\mathcal B(0)=0$. Thus the principal part of the transform is $(s^{-2}+Cs^{-1})/(\pi b)$.

Subtract a smooth function of $T$ equal to zero below zero and $(T+C)/(\pi b)$ above one. Its transform has the same principal part and decays as $O(|s|^{-2})$ for $|\Im s|\ge1$ uniformly up to the imaginary axis by two integrations by parts. The difference of transforms has an integrable common majorant on $0<\Re s\le1/4$ by the bound on $\mathcal B$ and the sine factor. Fourier inversion on these verticals, then dominated convergence to the imaginary axis at fixed $T$ and the Riemann--Lebesgue lemma give \eqref{qasy}. Continuity follows from the kernel norm integral.

\section{Counting without smoothing}
The function $v^{-1}q(t-2\log v)$ is positive and decreasing. Since $y_j=j+O(1)$, comparison with sums shifted by fixed integers costs $O(t/J)$ at the cut. By \eqref{tail}, \eqref{qasy} and the exponential bound at negative arguments,
\[
 \sum_{j\ge J}(R_t)_{jj}
 =\tfrac12\int_{-\infty}^{t-2X}q(T)dT+O(t/J+1)
 =\frac{(L-2X)^2}{4\pi^2}+o(t).
\]
Combining with \eqref{head} cancels the cut:
\[
 4\pi^2M(t)=D_0^2+4D_0+o(t),\qquad
 D_0+2\log D_0=t+C+2\mu+2\log(IG).
\]
In particular $C+2\mu+2\log(IG)=\log(2\pi)+2\log2+2\log(2\pi)=c_0$.
It follows that $D_0=t-2\log t+c_0+o(1)$, proving \eqref{goal} for $M$.
Put $a_k=-\log\lambda_k$, $p(x)=(1+e^{-x})^{-1}$, $l=p'$. Then $M(t)=\sum p(t-a_k)$ and $[M(t+h)-M(t)]/t\to h/(2\pi^2)$ for fixed $h>0$. The difference $M(v+2)-M(v-1)$ counts each $a_k\in[v,v+1]$ with weight at least $p(1)-p(-1)>0$. Thus each unit interval $[v,v+1]$ contains the negative logarithms of $O(1+|v|)$ eigenvalues, using also the lower bound on $a_k$.

The measures $\eta_t=t^{-1}\sum\delta_{a_k-t}$ for $t\ge1$ have mass $O(1+|m|)$ on $[m,m+1]$. Every subsequential vague limit $\eta$ satisfies
\[
 \int[p(x+h-y)-p(x-y)]d\eta(y)=h/(2\pi^2)
\]
by exponential tails. Divide by $h$ and pass to zero to get $l*\eta=1/(2\pi^2)$. The beta integral gives $\widehat l(\xi)=\pi\xi/\sinh(\pi\xi)$, with value one at zero. Fourier transformation of tempered distributions and division locally on compactly supported tests show $\eta=(1/(2\pi^2))dy$. Local boundedness gives vague precompactness, so the full family converges. Consequently
\[
 [N(t)-M(t)]/t=\int[\ind_{\{y<0\}}-p(-y)]d\eta_t(y)\to0
\]
by uniform tails, absence of a limiting atom at zero and oddness almost everywhere.

This proves \eqref{goal}. Define $F_0(t)=t^2-4t\log t+(4+2c_0)t$ and put
\[
 t_k=2\pi\sqrt k+\log k-2-\log(8\pi).
\]
Indeed $2\log(2\pi)-c_0=-\log(8\pi)$, so $F_0(t_k)=4\pi^2 k+o(\sqrt k)$.
At $t_k\pm\delta$ with fixed $\delta>0$ the change is $\pm4\pi\delta\sqrt k+o(\sqrt k)$. Thus the strict counts bracket $k$ and $a_k=t_k+o(1)$. Consequently
\[
 \lambda_k(P)\sim 8\pi e^2 k^{-1}\exp(-2\pi\sqrt k).
\]
The identity $e^{2+\log(8\pi)}=8\pi e^2$ accounts for the constant before taking the square root. The ratio at each fixed index shift tends to one. Applying the compression bounds of Section 1 and then letting $m$ tend to infinity proves Theorem~\ref{main}.

\begin{proof}[Proof of Corollary~\ref{count}]
The same compression bounds put $N_A(u)$ between $N(2u+2\log\delta_m)-m$ and $N(2u)+m$. Apply \eqref{goal} at fixed $m$ and then send $m$ to infinity after division of the discrepancy by $u$.
\end{proof}

\section{Numerical check}\label{num}
Use the exact positive rank-one decomposition of Section 1. Approximate the counting measure on dyadic index blocks by discrete Gaussian quadrature, retaining short blocks exactly. For the weighted Cauchy part with weights $d_i$ including square roots of quadrature weights, a pivot $h$ subtracts a column outer product with entries $\sqrt{2h}d_i/(y_i+h)$, leaving the same kernel with weights $d_i(y_i-h)/(y_i+h)$. Append the rank-one column before taking singular values. The script compares two triples of cutoff, quadrature order and pivot count, $(2^{100},28,350)$ and $(2^{112},34,380)$. These computations are diagnostic only.
\[
\begin{array}{c|rrrrrr}
 k&10&40&80&120&160&200\\ \hline
 \sqrt{k}e^{\pi\sqrt{k}}\sigma_k&14.55795&13.98178&13.85919&13.81028&13.78259&13.76430
\end{array}
\]
The predicted limit is $13.627444179\ldots$.

For $u=\log(1/\delta)$, the refined estimate drops the $o(u)$ term in Corollary~\ref{count}. The leading estimate is $u^2/\pi^2$. Both numerical runs gave the same counts.
\begin{center}
\begin{tabular}{@{}crrr@{}}
\toprule
Cutoff $\delta$ & Computed count & Refined estimate & Leading estimate\\
\midrule
$10^{-2}$ & 4 & 4.23 & 2.15\\
$10^{-3}$ & 7 & 7.39 & 4.83\\
$10^{-4}$ & 11 & 11.46 & 8.60\\
$10^{-8}$ & 37 & 37.53 & 34.38\\
\bottomrule
\end{tabular}
\end{center}
The asymptotic remainder gives no finite-cutoff guarantee for the rounded count.

\paragraph{Use of AI.} OpenAI ChatGPT and Anthropic Claude were used in the research and numerical exploration. ChatGPT was also used to develop the proof and draft the manuscript.

\end{document}